\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathrsfs,mathtools,enumitem}
\usepackage{microtype}
\usepackage{needspace}
\usepackage[hyphens]{url}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\UB}{UB}
\DeclareMathOperator{\pol}{pol}
\DeclareMathOperator{\width}{width}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em}
\setlist[itemize]{leftmargin=1.7em}
\allowdisplaybreaks[1]
\title[Positive bases and polytopes for LP algebras]{Positive bases and polytopes for Laurent phenomenon algebras}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{November 10, 2026}
\hypersetup{pdftitle={Positive bases and polytopes for Laurent phenomenon algebras},pdfauthor={Qiyue Tang},pdfsubject={Graph LP multiplication positivity and polytopal realizations of linear LP algebras}}
\begin{document}
\begin{abstract}
We prove that the cluster monomials of every graph Laurent phenomenon algebra form an atomic positive basis.
For every finite normalized Laurent phenomenon algebra over a unique factorization domain, we construct a simple lattice polytope with unimodular normal fan whose polar realizes the cluster complex.
We also prove that cluster monomials form a basis of the upper algebra in the finite case.
In particular, every linear Laurent phenomenon algebra admits such a polyhedral realization.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:introduction}

Fomin and Zelevinsky introduced cluster algebras to study total
positivity and canonical bases \cite{FZ02}. Their generators occur
in overlapping algebraically independent sets, called clusters.
Mutation replaces one generator through a binomial exchange relation,
and every resulting generator is a Laurent polynomial in every
cluster. Their separate treatment of the Laurent phenomenon
\cite{FZLaurent02} established a caterpillar argument for more general
systems of rational recurrences. Two questions accompanying these
constructions concern the signs of Laurent coefficients and the
combinatorics of the collection of clusters. For cluster algebras,
Fomin and Zelevinsky classified finite type by finite root systems
\cite{FZ03}. Chapoton, Fomin and Zelevinsky realized the corresponding
cluster complexes as the boundaries of simplicial polytopes dual to
generalized associahedra \cite{CFZ02}.

Lam and Pylyavskyy introduced Laurent phenomenon algebras, or LP
algebras, in their 2012 preprints, published as \cite{LP16,LPGraph16}.
Their seeds permit arbitrary irreducible exchange polynomials over a
unique factorization domain (UFD). The mutation rule first associates to
an exchange polynomial $F_i$ a Laurent polynomial $\widehat F_i$
by dividing by a monomial in the other cluster variables. It then
updates the exchange polynomials by substitution and removal of
specified polynomial factors. Lam and Pylyavskyy proved the Laurent
phenomenon for this rule and classified finite-type LP algebras of
rank two \cite{LP16}. Their linear and graph examples
\cite{LPGraph16} led to questions about positive bases and
polytopality in higher rank. The present paper addresses their
Conjectures~7.3(2) and~7.6.

\subsection{Graph LP algebras and positive bases}

Let $\Gamma$ be a directed graph on $[n]=\{1,\ldots,n\}$ without
loops or multiple edges. Its graph LP algebra $\mathcal A_\Gamma$
has coefficient ring $R=\Z[A_1,\ldots,A_n]$, initial cluster
$(X_1,\ldots,X_n)$, and exchange polynomials
\begin{equation}\label{eq:intro-graph}
 F_i=A_i+\sum_{i\to j}X_j.
\end{equation}
The parameters $A_1,\ldots,A_n$ are algebraically independent.
Lam and Pylyavskyy described the cluster variables by strongly
connected vertex sets and the clusters by nested collections
\cite[Theorem~1.1]{LPGraph16}. This description proves finite type
and gives canonical representatives of the variables by sums over
acyclic functions. Their Conjecture~7.3 asserts that cluster monomials
form an $R$-basis and that every monomial in cluster variables has a
nonnegative expansion in that basis. A cluster monomial uses variables
from a single cluster; an arbitrary monomial in cluster variables may
use several clusters.

The positivity of a basis can be formulated through Laurent
expansions in all clusters. Sherman and Zelevinsky characterized
canonical bases in rank-two cluster algebras of finite and affine
types by this property \cite{SZ04}. Cerulli Irelli proved that cluster
monomials form the atomic basis in coefficient-free skew-symmetric
cluster algebras of finite type \cite{CI11}. His proof combines a
cluster-monomial basis, Laurent positivity, and the proper Laurent
monomial property: a monomial from another cluster contributes no
coefficient to a distinct cluster monomial in its own chart.
Reading such a coefficient determines the corresponding basis
coefficient.

For graph LP algebras, Banaian, Chepuri, Kelley and Zhang obtained
positive Laurent expansions in rooted clusters of tree graphs and
gave a hyper-$T$-path expansion \cite{BCKZ22}. Dantas e Moura,
Telekicherla Kandalam and Woodruff proved the cluster-monomial basis
assertion for every graph, as well as the nonnegative multiplication
assertion for bidirected trees \cite{DKW25}. Glew proved Laurent
positivity for every graph variable in every graph cluster, with
coefficients in $\Z_{\geq0}[A_1,\ldots,A_n]$ \cite{Glew26}.
Cao established Newton-polytope containment and global-monomial
avoidance for positive spaces \cite{Cao26}. In particular, his
avoidance result supplies the monomial separation used in the
coefficient argument above. Together, the graph basis theorem,
Glew's positivity theorem, and Cao's separation theorem imply graph
atomicity. We give a direct proof of the required separation for LP
mutations over a UFD, and deduce atomicity over the original graph
coefficient ring.

Put $R_+=\N[A_1,\ldots,A_n]$, where $\N=\Z_{\geq0}$, and let
$\mathcal B_\Gamma$ be the set of distinct cluster monomials in the
canonical graph normalization. For a cluster $C$, write
$\mathbf x_C$ for any ordering of its coordinates, and set
\[
 \mathcal A_{\Gamma,+}
 =\mathcal A_\Gamma\cap\bigcap_C R_+[\mathbf x_C^{\pm1}].
\]
A basis is \emph{atomic positive} if its finite $R_+$-linear
combinations are exactly these universally Laurent-positive elements.

\begin{theoremA}
For every finite directed graph without loops or multiple edges,
\[
 \mathcal A_{\Gamma,+}
   =\bigoplus_{b\in\mathcal B_\Gamma}R_+b.
\]
In particular, for $b_1,b_2\in\mathcal B_\Gamma$ there is a unique
finite expansion
\[
 b_1b_2=\sum_{b\in\mathcal B_\Gamma}c_b(A)b,
 \qquad c_b(A)\in\N[A_1,\ldots,A_n].
\]
Every monomial in cluster variables has such a nonnegative expansion.
\end{theoremA}

Theorem~\ref{thm:graph-atomic} proves this statement and hence
Conjecture~7.3(2) of \cite{LPGraph16}. The coefficients are
nonnegative polynomials in the parameters $A_i$.

\subsection{Finite LP algebras and polytopes}

Lam and Pylyavskyy called an LP algebra \emph{linear} if it has a
seed whose exchange polynomials have total degree at most one in
the mutable variables. They conjectured that every linear LP
algebra is of finite type \cite[Conjecture~7.5]{LPGraph16}.
Their Conjecture~7.6 asks for a simple convex polytope with vertices
indexed by clusters and facets indexed by cluster variables.
The required face correspondence says that the facets containing
a face are indexed by the variables common to all its vertex
clusters. For graph LP algebras, their nested-collection description
identifies the cluster complex with an extended nested complex.
Dao, Meng, Wellman, Xu, Yost-Wolff and Yu realized every extended
nested complex of a building set as a simplicial-polytope boundary
\cite{DMWXYZ19}. The dual extended nestohedron therefore gives the
requested realization for graph LP algebras.

For finite-type cluster algebras, polyhedral realizations also
reflect the geometry of Laurent exponents. Hohlweg, Pilaud and
Stella constructed polytopes whose normal fans are the finite-type
$g$-vector fans \cite{HPS18}. Bazier-Matte, Chapelier-Laget,
Douville, Mousavand, Thomas and Y{\i}ld{\i}r{\i}m related generalized
associahedra to Newton polytopes of $F$-polynomials in simply laced
finite type \cite{BMCDMTY24}. For acyclic seeds of finite Dynkin
type, Arkani-Hamed, He and Lam identified the normal fan of the
Minkowski sum of the $F$-polynomial Newton polytopes with the
$g$-vector fan for the dual exchange matrix
\cite[Theorem~2.4]{AHL21}. These works connect finite-type cluster
fans with Newton polytopes. We construct a regular unimodular
fan and a polytope for every finite LP mutation pattern.

Daisey proved that every linear LP algebra over a UFD is of finite
type \cite{Dai26}. His theorem includes linear seeds with coefficient
relations and vanishing constant terms. The resulting finite
normalizations allow the construction below to apply to the full
linear class. Here an LP pattern uses the Lam--Pylyavskyy mutation
rule, and it is \emph{normalized} if it is mutation closed and
contains exactly one seed in each coefficient-unit equivalence class.
The cluster complex has the cluster variables as vertices and the
subsets of clusters as faces. Section~\ref{sec:algebra} gives the
precise conventions for arbitrary patterns.

\begin{theoremB}
Let $\mathcal A$ be an LP algebra of rank $n$ over a UFD $R$,
with a finite normalized mutation pattern. There is an
$n$-dimensional simple lattice polytope whose polar has boundary
complex isomorphic to the cluster complex of $\mathcal A$.
The normal fan of the simple polytope is unimodular.
Its vertices correspond to clusters, its facets correspond to
cluster variables, and vertex--facet containment corresponds to
membership of a variable in a cluster.
\end{theoremB}

Theorem~\ref{poly:theorem} constructs the polytope and proves the
full face correspondence. Combining it with Daisey's theorem yields
Corollary~\ref{cor:linear-polytope}: every linear LP algebra admits
this realization in a finite normalized pattern. Thus
Conjecture~7.6 of \cite{LPGraph16} holds with a lattice polytope.

\subsection{The construction}

Two algebraic results underlie the argument. Fei proved that the
intersection of the Laurent rings of a seed and its immediate
neighbors equals the upper LP algebra $\mathcal U$, the intersection
of all cluster Laurent rings \cite[Theorem~1.3]{Fei26}.
Du and Li proved that a cluster determines its seed up to the
coefficient-unit equivalence \cite[Theorem~3.1]{DL22}.
Section~\ref{sec:algebra} includes proofs of these results from the
LP caterpillar lemmas, together with the primality of cluster
variables in the upper algebra.

Fix an initial cluster and a real weight vector whose coordinates
are linearly independent over $\Q$. In each successive LP chart,
mutation transforms the weight by an integral matrix of determinant
$-1$. Distinct Laurent monomials then have distinct weights. The
unique term of greatest weight gives transport identities for
Newton support functions, valid over the coefficient UFD. These
identities transport Newton-polytope containment between charts
and separate distinct cluster monomials. This extends the
support argument used for positive spaces in \cite{Cao26} to the
ordinary LP exchange rule.

For a cluster variable $v$, let $g(v)$ be the exponent of its
largest-weight Laurent term in the initial cluster. For finite
patterns we prove that the cluster cones generated by these
vectors form a complete unimodular fan. For each cluster $C$, let
$P_C(v)$ be the Newton polytope of $v$ in its mutable coordinates.
Define the integer height
\begin{equation}\label{eq:intro-height}
 H(v)=\sum_C\sum_{j=1}^n
       \left(\max_{a\in P_C(v)}a_j-\min_{a\in P_C(v)}a_j\right).
\end{equation}
The transport identities give weak convexity at every wall.
A nonmonomial exchange contributes a strictly positive integer
from its own chart. In a monomial exchange, the ordinary LP
axioms force all shared-coordinate exponents to be nonpositive.
A uniform rescaling of $H$, followed by addition of $1$ to each
height, makes every wall inequality strict. The resulting support
function defines the polytope of Theorem~B.

The complete fan also gives a finite reduction of every element
of the upper LP algebra to cluster monomials. Each subtraction
coefficient is read in a cluster containing the chosen monomial,
and the Newton polytope of every remainder stays inside the
original one. This proves that cluster monomials form an $R$-basis
and that $\mathcal A=\mathcal U$ for every finite normalized LP
pattern. In the graph case, coefficient extraction and Glew's
theorem determine the positive cone and give Theorem~A.

Section~\ref{sec:algebra} gives the LP and upper-algebra preliminaries.
Section~\ref{sec:newton} proves Newton-support transport and monomial
separation. Sections~\ref{sec:leading-fan}--\ref{sec:polytope}
construct the fan and polytope. Sections~\ref{sec:basis}
and~\ref{sec:graph-atomicity} prove the basis and atomicity results.

\section{LP mutation and algebraic preliminaries}\label{sec:algebra}

Throughout, $R$ is a commutative unique factorization domain, $K$ is its
fraction field, and $\mathcal F$ is a rational function field of
transcendence degree $n\geq 1$ over $K$.  Two nonzero elements of $\mathcal F$ are
\emph{associated over $R$} if their quotient belongs to $R^\times$.
All LP algebras below use the ordinary mutation of Lam and Pylyavskyy
\cite{LP16}.

\subsection{Seeds, mutation, and normalization}

A \emph{seed} $T=(\mathbf q,\mathbf F)$ consists of a cluster
$\mathbf q=(q_1,\ldots,q_n)$ of algebraically independent elements with
$\mathcal F=K(q_1,\ldots,q_n)$ and exchange polynomials
$F_1,\ldots,F_n\in R[q_1,\ldots,q_n]$.  Each $F_i$ is nonzero,
irreducible, and a nonunit; no coordinate $q_j$ divides $F_i$, and
$F_i$ is independent of $q_i$.  The indexing only records the
correspondence between a variable and its exchange polynomial.
In particular, an irreducible element of $R$ is an allowed exchange
polynomial.

For $a=(a_1,\ldots,a_n)\in\mathbb Z^n$, write
$\mathbf q^a=\prod_jq_j^{a_j}$, and let $[\mathbf q^a]G$ denote
its coefficient in a Laurent polynomial $G$.  Exponent and weight
vectors are columns, $e_i$ is the $i$th standard basis vector, and
$\langle a,u\rangle=\sum_ja_ju_j$ is the standard pairing.
When coordinates are ordered, mutation retains the positions of the
unchanged coordinates; reordering acts by the corresponding permutation
matrix.

For a nonzero Laurent polynomial $G$ in coordinates $\mathbf q$, put
\begin{equation}\label{eq:pol}
 \pol_{\mathbf q}(G)
   =G\prod_{j=1}^n q_j^{-m_j},
 \qquad
 m_j=\min\{a_j:[\mathbf q^a]G\neq 0\}.
\end{equation}
Thus $\pol_{\mathbf q}(G)$ is polynomial and has no
coordinate factor.  This operation retains the coefficient content.

The \emph{exchange Laurent polynomial} at $q_i$ is
\begin{equation}\label{eq:hat-definition}
 \widehat F_i=F_i\prod_{j\neq i}q_j^{-e_{ij}},
 \qquad e_{ij}\in\mathbb Z_{\geq 0}.
\end{equation}
For each $j\neq i$ and a new indeterminate $\xi$, its defining
requirement is that
\[
 \left.\widehat F_i\right|_{q_j=F_j/\xi}
 \in R[q_1^{\pm1},\ldots,q_{j-1}^{\pm1},\xi^{\pm1},
                   q_{j+1}^{\pm1},\ldots,q_n^{\pm1}]
\]
and that this element is not divisible by $F_j$ in the displayed ring.
Equivalently, $e_{ij}$ is the $F_j$-adic order of
$F_i|_{q_j=F_j/\xi}$ in that Laurent ring.  These conditions determine
the exponents uniquely \cite[Lemmas~2.3--2.4]{LP16}.
If $e_{ij}>0$, then $F_j$ is independent of $q_i$.  Indeed, writing
$F_i=\sum_{r\geq0}b_rq_j^r$ gives $b_0\neq0$, and divisibility after
substitution implies $F_j\mid b_0$.  This divisibility holds already
in the polynomial ring, since no coordinate divides $F_j$.
As $b_0$ is independent of $q_i$, additivity of polynomial degree
proves the assertion.

Mutation at $k$, denoted by $\mu_k$, replaces $q_k$ by $q_k'$ according to
\begin{equation}\label{eq:lp-exchange}
 q_kq_k'=\widehat F_k
\end{equation}
and retains the other coordinates.  The new exchange polynomial at
$q_k'$ is exactly $F_k$.  For $j\neq k$, if $F_j$ is independent of
$q_k$, its new exchange polynomial is an $R$-unit multiple of $F_j$.
Otherwise set
\[
 Z=\left.\widehat F_k\right|_{q_j=0},
 \qquad
 G_j=\left.F_j\right|_{q_k=Z/q_k'}.
\]
The preceding observation ensures that this specialization of
$\widehat F_k$ is defined; the absence of a $q_j$ factor ensures
$Z\neq0$.  In the Laurent UFD
\[
 R[q_\ell^{\pm1}:\ell\neq j,k][(q_k')^{\pm1}],
\]
remove from $G_j$ every prime factor that divides $Z$, with its full
multiplicity in $G_j$.  Apply $\pol$ in the new
coordinates to the result.  The resulting polynomial, up to a unit of
$R$, is the new exchange polynomial at $q_j$.
This rule produces a seed and is reversible with the permitted
choices of units \cite[Section~2.2]{LP16}.

Two seeds are \emph{equivalent} if, after a permutation, their
corresponding variables and exchange polynomials are associated over
$R$ as elements of $\mathcal F$.  Mutation respects this equivalence
\cite[Lemma~3.1]{LP16}.  An LP mutation pattern is a connected
collection of seeds closed under mutation with specified unit
choices.  Its LP algebra $\mathcal A$ is the $R$-subalgebra of
$\mathcal F$ generated by all cluster variables.  A pattern is
\emph{normalized} if it contains exactly one seed in each of its
seed-equivalence classes.  A \emph{normalization} is a
mutation-compatible choice of equivalent representative seeds.
The LP algebra is of \emph{finite type} if it admits a normalization
with finitely many seeds.  A cluster monomial is a product of
variables from one cluster with nonnegative integer exponents.

Write
\[
 \mathcal L(T)=R[q_1^{\pm1},\ldots,q_n^{\pm1}],
 \qquad
 \mathcal U=\bigcap_T\mathcal L(T),
\]
where the intersection runs over the mutation pattern.  This intersection
is the \emph{upper LP algebra}.  The Laurent
phenomenon \cite[Theorem~5.1]{LP16} says that every cluster variable
belongs to every $\mathcal L(T)$; hence
$\mathcal A\subseteq\mathcal U$.  Passing to an equivalent seed does
not change its Laurent ring.

\subsection{A finite intersection and prime cluster variables}

The following local result is the caterpillar lemma.
Unchanged coordinates are omitted from its notation.

\begin{lemma}[Lam--Pylyavskyy, Lemmas~5.2--5.4 \cite{LP16}]
\label{lem:caterpillar}
For a three-step mutation path in two distinct directions,
\[
 T_0=(x,y)\longleftrightarrow T_1=(z,y)
       \longleftrightarrow T_2=(z,u)
       \longleftrightarrow T_3=(v,u),
\]
one has $u,v\in\mathcal L(T_0)$ and
\[
 \gcd_{\mathcal L(T_0)}(z,u)
   =\gcd_{\mathcal L(T_0)}(z,v)=1.
\]
Here a greatest common divisor equal to $1$ means that all common
divisors are units.  The assertion includes associated exchange
polynomials and irreducible constant exchange polynomials.
\end{lemma}

\begin{proposition}[Fei {\cite[Theorem~1.3]{Fei26}}]
\label{prop:upper-bound}
For every seed $T$, one has
\begin{equation}\label{eq:upper-bound}
 \mathcal U=\UB(T)
 :=\mathcal L(T)\cap\bigcap_{i=1}^n\mathcal L(\mu_iT).
\end{equation}
\end{proposition}

\begin{proof}
In the notation of Lemma~\ref{lem:caterpillar}, set
$L_a=\mathcal L(T_a)$.  The element $z$ is an irreducible exchange
polynomial times a Laurent unit in the UFD $L_0$, and therefore is
prime in $L_0$.  If $h\in L_1\cap L_3$, Laurentness of $u,v$ gives
expressions
\[
 h=\frac{a}{z^r}=\frac{b}{u^sv^t},
 \qquad a,b\in L_0,\quad r,s,t\in\mathbb Z_{\geq0}.
\]
Clearing denominators and using the two coprimalities gives
$z^r\mid a$, whence $h\in L_0$.  Reversing the path gives the second
of the inclusions
\begin{equation}\label{eq:four-ring}
 L_1\cap L_3\subseteq L_0,
 \qquad L_0\cap L_2\subseteq L_3.
\end{equation}

Let $T'=\mu_kT$.  For $j\neq k$, apply
\eqref{eq:four-ring} to the path
\[
 \mu_jT\longleftrightarrow T
          \longleftrightarrow T'
          \longleftrightarrow\mu_jT'.
\]
It follows that
\[
 \mathcal L(\mu_jT)\cap\mathcal L(T')
       \subseteq\mathcal L(\mu_jT'),
 \qquad
 \mathcal L(T)\cap\mathcal L(\mu_jT')
       \subseteq\mathcal L(\mu_jT).
\]
Together with the two rings $\mathcal L(T)$ and $\mathcal L(T')$
common to the upper bounds, these inclusions give
$\UB(T)=\UB(T')$.
For $n=1$ the same equality follows directly from reversibility.
Connectedness now shows that the common upper bound lies in every
seed Laurent ring, proving \eqref{eq:upper-bound}.
\end{proof}

The next consequence is also recorded in \cite[Section~3]{Dai26}.

\begin{lemma}\label{lem:primes}
Every cluster variable is a prime nonunit in $\mathcal U$, and
$\mathcal U^\times=R^\times$.  More precisely, for any cluster
$\mathbf q=(q_1,\ldots,q_n)$ there are discrete valuations
$\nu_i:\mathcal F^\times\to\mathbb Z$ such that, for all $i,j$
and every $0\neq h\in\mathcal U$,
\begin{equation}\label{eq:neighbor-valuations}
 \begin{gathered}
 \nu_i(q_j)=\delta_{ij},\qquad
 \nu_i(h)\geq0,\\
 \nu_i(h)>0\ \Longleftrightarrow\ h\in q_i\mathcal U.
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Fix a seed $T$ with cluster $\mathbf q$ and put
$L_i=\mathcal L(\mu_iT)$.  Since $F_i$ is independent of $q_i$ and
has no coordinate factor, it is a prime nonunit of
$R[q_j^{\pm1}:j\neq i]$, and remains so in
$L_i=R[q_j^{\pm1}:j\neq i][(q_i')^{\pm1}]$.
The exchange relation makes $q_i$ a Laurent unit times $F_i$ in
$L_i$.  We claim that
\begin{equation}\label{eq:prime-contraction}
 q_i\mathcal U=\mathcal U\cap F_iL_i.
\end{equation}
One inclusion is immediate.  If $h$ belongs to the right hand side,
then $h/q_i\in L_i$.  It also belongs to $\mathcal L(T)$ and every
$\mathcal L(\mu_jT)$ with $j\neq i$, because $q_i$ is an unchanged
invertible coordinate in those rings.  Proposition~\ref{prop:upper-bound}
therefore gives $h/q_i\in\mathcal U$.  This proves the claim.
The right hand side of \eqref{eq:prime-contraction} is the
contraction of a proper prime ideal, proving primality and
noninvertibility of $q_i$ in $\mathcal U$.

Take $\nu_i$ to be the $F_i$-adic valuation of the fraction field of
the UFD $L_i$.  Equation~\eqref{eq:prime-contraction} and the exchange
relation give all assertions in \eqref{eq:neighbor-valuations}.
Finally, a unit $h$ of $\mathcal U$ is a unit of $\mathcal L(T)$, so
\[
 h=\varepsilon\prod_{j=1}^nq_j^{a_j},
 \qquad\varepsilon\in R^\times,\quad a_j\in\mathbb Z.
\]
Both $h$ and $h^{-1}$ belong to $\mathcal U$; applying $\nu_i$
gives $a_i\geq0$ and $-a_i\geq0$.  Thus every $a_i$ vanishes, and
$h\in R^\times$.
\end{proof}

In particular, products of cluster variables have unique
factorizations into their $R$-association classes: if two such
products differ by a unit of $R$, then the multiplicity of each
class is the same on both sides.  Indeed, a prime dividing a product
divides one factor; two prime nonunits related by divisibility are
associated.  Successive cancellation identifies every multiplicity.

\begin{lemma}[Du--Li {\cite[Theorem~3.1]{DL22}}]
\label{lem:seed-rigidity}
Two seeds in the same LP mutation pattern whose clusters agree up
to coefficient units are equivalent.  Consequently, a set of
cluster-variable $R$-association classes determines at most one
seed-equivalence class.
\end{lemma}

\begin{proof}
Match the coordinates and express both seeds in common coordinates
$\mathbf q$, allowing coefficient-unit rescaling.  Fix $i$ and
write their two exchange relations in these coordinates as
\[
 q_i u_i=E_i,\qquad q_i u_i'=E_i',
 \qquad E_i,E_i'\in B_i:=R[q_j^{\pm1}:j\neq i].
\]
Here $u_i$ and $u_i'$ are the respective mutation partners, and
$\pol_{\mathbf q}(E_i)$ and
$\pol_{\mathbf q}(E_i')$ are coefficient-unit
multiples of the original exchange polynomials in these
coordinates.  The Laurent phenomenon puts
$u_i=(E_i/E_i')u_i'$ in $B_i[(u_i')^{\pm1}]$.
Since $u_i'$ is transcendental over the fraction field of $B_i$,
uniqueness of Laurent coefficients gives $E_i/E_i'\in B_i$.
Interchanging the seeds gives its reciprocal in $B_i$.
Thus $E_i/E_i'$ is a Laurent unit, namely a coefficient unit times
a monomial in the shared coordinates.  Applying
$\pol_{\mathbf q}$ shows that the two exchange
polynomials are associated over $R$.  This holds for every $i$,
and proves seed equivalence.
\end{proof}

\subsection{Representative coordinates and the finite-type input}

Choose a set $\mathscr V$ consisting of exactly one representative
of each cluster-variable $R$-association class.  In every cluster,
replace its variables by these representatives, and write $\mathscr C$
for the resulting family
of sets $C$.  Such a set is still a transcendence basis, and
Lemma~\ref{lem:seed-rigidity} identifies $\mathscr C$ with the
seed-equivalence classes of the pattern.  We write
$\mathbf x_C=(x_{1;C},\ldots,x_{n;C})$ for an ordering of $C$.
The \emph{cluster complex} is the abstract simplicial complex on
$\mathscr V$ whose faces are the subsets contained in a cluster.
The \emph{exchange graph} has seed-equivalence classes as vertices
and mutations as edges.

These replacements are changes of coordinates by units of $R$.
They preserve all Laurent rings, $\mathcal A$, and $\mathcal U$.
They also preserve every Laurent support: in the rescaled coordinates
$\varepsilon_jq_j$, with $\varepsilon_j\in R^\times$, the
coefficient at exponent $a$ is multiplied by the unit
$\prod_j\varepsilon_j^{-a_j}$.  Multiplying the expanded element
itself by an $R$-unit has
the same property.  An exchange relation in these coordinates
still has the form
\begin{equation}\label{eq:representative-exchange}
 vv'=\varepsilon F\prod_{s\in C\setminus\{v\}}s^{-e_s},
 \qquad\varepsilon\in R^\times,\quad e_s\geq0,
\end{equation}
where $F$ is irreducible, a nonunit, and has no coordinate factor
in the shared variables.  In the following sections, cluster monomials
are formed from $\mathscr V$.  Proposition~\ref{norm:representatives}
will identify the actual variables of a finite normalized pattern
with one such set of representatives.

We finally record the finite-type theorem used to pass from
arbitrary finite patterns to linear initial seeds.

\begin{theorem}[Daisey, Theorem~1.2 \cite{Dai26}]
\label{thm:daisey}
Let an ordinary LP algebra over a UFD $R$ have a seed with exchange
polynomials
\[
 F_i=a_{i0}+\sum_{j\neq i}a_{ij}q_j,
 \qquad a_{ij}\in R.
\]
Then it has finitely many cluster-variable $R$-association classes
and admits a finite normalization.
\end{theorem}

Here linear means total degree at most one in the mutable
variables.  Thus Theorem~\ref{thm:daisey} permits irreducible
constant exchanges, vanishing constant terms, relations among
the coefficients, and arbitrary characteristic, subject to the
seed axioms.  The polyhedral construction below applies to every
finite normalized ordinary LP pattern.
\section{Newton polytopes and monomial separation}\label{sec:newton}

We use the representative charts $C\in\mathscr C$ fixed in
Section~\ref{sec:algebra}.

\subsection{Support functions and weights}

For a chart $C$ and a nonzero Laurent polynomial
\[
 f=\sum_{a\in\Z^n}c_a\mathbf x_C^a,
 \qquad c_a\in R,
\]
define
\[
 \begin{gathered}
 \supp_C(f)=\{a:c_a\ne0\},\qquad
 P_C(f)=\conv\supp_C(f),\\
 h_{C,f}(u)=\max_{a\in P_C(f)}\langle a,u\rangle
 \quad(u\in\R^n).
 \end{gathered}
\]
Here $\conv$ denotes the convex hull.
For a nonzero coefficient $c\in R$ one has $P_C(cf)=P_C(f)$.
We use the same support notation for Laurent polynomials with
coefficients in $K$.
Also, for nonzero Laurent polynomials $f_1,f_2$,
\begin{equation}\label{eq:newton-product}
 P_C(f_1f_2)=P_C(f_1)+P_C(f_2).
\end{equation}
Here $P+Q=\{p+q:p\in P,\ q\in Q\}$ is the Minkowski sum.
To check this identity over
any domain, take a weight exposing a single vertex of each
factor. The two highest terms have nonzero product and cannot
cancel. Their weights add. Such weights are dense, so equality
of support functions holds at every weight, proving
\eqref{eq:newton-product}.

A vector $u\in\R^n$ will be called \emph{rationally independent}
if $\langle a,u\rangle=0$ with $a\in\Z^n$ implies $a=0$.
These vectors are dense.  Indeed, in a product of nonempty open
intervals, choose the first coordinate nonzero and each subsequent
coordinate outside the rational span of its predecessors.  Each
forbidden span is countable, so every choice is possible.
For such $u$, every nonzero
Laurent polynomial in $\mathbf x_C$ has a unique term of largest
$u$-weight. For $p,q\in K[\mathbf x_C^{\pm1}]\setminus\{0\}$ put
\begin{equation}\label{eq:weight-degree}
 \nu_{C,u}(p/q)=h_{C,p}(u)-h_{C,q}(u).
\end{equation}
If $p/q=r/s$, then $ps=rq$, and \eqref{eq:newton-product} gives
$h_{C,p}(u)+h_{C,s}(u)=h_{C,r}(u)+h_{C,q}(u)$.  Thus
\eqref{eq:weight-degree} is independent of the fraction.  The
product formula and passage to a common denominator give
\[
 \nu_{C,u}(fg)=\nu_{C,u}(f)+\nu_{C,u}(g),\qquad
 \nu_{C,u}(f+g)\le\max\{\nu_{C,u}(f),\nu_{C,u}(g)\},
\]
with $\nu_{C,u}(0)=-\infty$; equality holds in the second formula
when the two values differ. Every nonzero element of $K$ has
value zero. We use this maximum convention throughout.

\subsection{Transport through a mutation}

Consider adjacent charts $C,C'$ with shared coordinates
$s_1,\ldots,s_{n-1}$ and exchanged coordinates $x,x'$, satisfying
\begin{equation}\label{eq:local-exchange-newton}
 xx'=E(s),\qquad 0\ne E\in R[s_1^{\pm1},\ldots,s_{n-1}^{\pm1}].
\end{equation}
We write $\supp E$ for its support in the shared coordinates,
and insert a zero in the exchanged position when regarding its
exponents as vectors in $\Z^n$.  In ordered coordinates where
$x$ has index $i$, define the map $\tau_i:\R^n\to\R^n$ by
\begin{equation}\label{eq:tropical-flip}
 (\tau_i(u))_j=u_j\quad(j\ne i),\qquad
 (\tau_i(u))_i=-u_i+h_{C,E}(u).
\end{equation}
The polynomial $E$ does not involve coordinate $i$, so this map
is an involution. In particular, it is a continuous piecewise
integral linear homeomorphism.

Suppose that $u$ is rationally independent, and let
$\alpha\in\Z^n$, with $\alpha_i=0$, be the exponent of the
unique highest-weight term of $E$. Then $\tau_i(u)=B_\alpha u$,
where $B_\alpha$ is the identity matrix with row $i$ replaced
by $(\alpha-e_i)^{\mathsf T}$.  Its determinant is $-1$, so
$B_\alpha\in\GL_n(\Z)$.  If
$\langle m,B_\alpha u\rangle=0$ for $m\in\Z^n$, then
$\langle B_\alpha^{\mathsf T}m,u\rangle=0$; rational independence
forces $B_\alpha^{\mathsf T}m=0$ and hence $m=0$.
Thus $\tau_i(u)$ is again rationally independent.  It is the vector of
$\nu_{C,u}$-values of the coordinates of $C'$.

If $f\ne0$ is Laurent in $C'$, its distinct Laurent terms have
distinct $\nu_{C,u}$-values. Its unique largest value cannot
cancel in their sum. Consequently, whenever $f$ is Laurent in
both charts,
\begin{equation}\label{eq:single-transport}
 h_{C,f}(u)=h_{C',f}(\tau_i(u))
\end{equation}
for rationally independent $u$. Both sides are continuous,
so the same identity holds for every real $u$.

\begin{proposition}[Newton transport]\label{prop:transport}
For any two cluster charts $C,D$, a mutation path gives a
piecewise integral linear homeomorphism
$\tau_{C,D}:\R^n\to\R^n$ such that, for every
$f\in\mathcal U\setminus\{0\}$,
\begin{equation}\label{eq:transport}
 h_{C,f}(u)=h_{D,f}(\tau_{C,D}(u))\qquad(u\in\R^n).
\end{equation}
This map is independent of the chosen path between the ordered
charts. For $f,g\in\mathcal U\setminus\{0\}$,
\begin{equation}\label{eq:containment-transport}
 P_C(f)\subseteq P_C(g)\quad\Longleftrightarrow\quad
 P_D(f)\subseteq P_D(g).
\end{equation}
\end{proposition}

\begin{proof}
Compose \eqref{eq:single-transport} along the path. Every
element of $\mathcal U$ is Laurent in all its charts, and every
elementary map is a homeomorphism preserving rational
independence. This proves \eqref{eq:transport}.
For a coordinate $x_{j;D}$ of $D$, the right side of that
identity is the $j$th coordinate of $\tau_{C,D}(u)$.
The left side depends only on the rational function $x_{j;D}$
and the initial chart $C$. These identities for all $j$
determine the map, proving path independence.

Containment of compact convex polytopes is equivalent to
inequality of their support functions at every real weight.
Use \eqref{eq:transport} for both $f$ and $g$ and the
surjectivity of $\tau_{C,D}$ to transport this inequality
in either direction. This gives
\eqref{eq:containment-transport}.
\end{proof}

\begin{corollary}[Exchange support identity]\label{cor:exchange-support}
For the exchange \eqref{eq:local-exchange-newton}, any chart
$D$ and any $u\in\R^n$ satisfy
\begin{equation}\label{eq:exchange-support}
 h_{D,x}(u)+h_{D,x'}(u)
 =\max_{\beta\in\supp E}\sum_{j=1}^{n-1}\beta_jh_{D,s_j}(u).
\end{equation}
\end{corollary}

\begin{proof}
The rational function $xx'=E(s)$ belongs to $\mathcal U$.
Transport its support function from $D$ to the chart
$C=\{x,s_1,\ldots,s_{n-1}\}$. The coordinates of the
transported weight are the support values of these variables
in $D$, by the preceding proof. In $C$, the support function
of $E$ is the maximum on the right of
\eqref{eq:exchange-support}. On the other hand,
\eqref{eq:newton-product} gives the sum on the left.
\end{proof}

\subsection{Separation of monomials}

\begin{lemma}[Monomial avoidance]\label{lem:avoidance}
Let $b,b'$ be cluster monomials in the fixed representatives.
If
$P_C(b)\subseteq P_C(b')$ for one chart $C$, then
$b=b'$.  In particular, if $b=\mathbf x_D^a$ and $b'\ne b$, then
\[
 a\notin P_D(b').
\]
\end{lemma}

\begin{proof}
Choose a chart $D'$ in which $b'$ is a monomial.
By Proposition~\ref{prop:transport},
$P_{D'}(b)\subseteq P_{D'}(b')$. The right side is a
singleton, so $b=cb'$ for a nonzero $c\in R$.
Choose a chart in which $b$ is a monomial with coefficient one.
The Laurent expansion of $b'=c^{-1}b$ in that
chart has coefficient $c^{-1}\in R$. Thus $c$ is a unit
of $R$.

By Lemma~\ref{lem:primes}, all factors of $b$ and $b'$ are prime
nonunits in $\mathcal U$, whose units are $R^\times$.
If a prime factor of $b$ divides $cb'$, it therefore divides
one factor of $b'$, and the two factors are associated.
They are equal because both belong to $\mathscr V$.
Successive cancellation identifies all factors with their
multiplicities; a product of remaining prime nonunits cannot be a
unit.  Thus $b=b'$.
Finally, $a\in P_D(b')$ would give
$P_D(b)=\{a\}\subseteq P_D(b')$ and hence $b=b'$, proving
the avoidance assertion.
\end{proof}

Cao's global monomial avoidance theorem for positive
spaces \cite[Theorem~2.5 and Corollary~2.7]{Cao26} uses
the same passage from Newton containment to a monomial
chart. Proposition~\ref{prop:transport} supplies the
containment statement needed here over $R$ directly.

\subsection{Leading exponents}

Fix a chart $C_0$ and a rationally independent weight
$w\in\R^n$. For $f\in\mathcal U\setminus\{0\}$, let
$g(f)\in\Z^n$ be the exponent of its unique largest-weight
term in $C_0$. Thus
\begin{equation}\label{eq:leading-product}
 \nu_{C_0,w}(f)=\langle g(f),w\rangle,
 \qquad g(ff')=g(f)+g(f')
\end{equation}
for nonzero $f,f'\in\mathcal U$.  The notation $g$ refers throughout to this
fixed chart and weight.

\begin{lemma}\label{lem:leading-injective}
Distinct cluster monomials in fixed representatives of
the variables have distinct vectors $g(b)$.
\end{lemma}

\begin{proof}
Suppose $g(b)=g(b')$ and choose a chart $D$ containing
the factors of $b'$, so that $b'=\mathbf x_D^a$.
The two functions have equal $\nu_{C_0,w}$-values.
The transported weight $\tau_{C_0,D}(w)$ is rationally
independent. If $a'$ is the leading exponent of $b$
in $D$, equality of the values gives
\[
 \langle a'-a,\tau_{C_0,D}(w)\rangle=0,
\]
and therefore $a'=a$. In particular $a\in P_D(b)$.
Since $P_D(b')=\{a\}\subseteq P_D(b)$,
Lemma~\ref{lem:avoidance} gives $b=b'$.
\end{proof}

\section{The complete leading exponent fan}
\label{sec:leading-fan}

Assume that the ordinary LP pattern has finitely many seed equivalence
classes.  We retain the representatives $\mathscr V$, the charts
$\mathscr C$, and the initial chart $C_0$ and weight $w$ fixed in
Section~\ref{sec:newton}.  An exchange between representative charts has
the form
\begin{equation}
  \begin{gathered}
  xx'=E(s_1,\ldots,s_{n-1}),\\
  C=\{x,s_1,\ldots,s_{n-1}\},\quad
  C'=\{x',s_1,\ldots,s_{n-1}\},
  \end{gathered}
  \label{fan:exchange}
\end{equation}
where $E$ has the form given in \eqref{eq:representative-exchange}.

For a finite set $S\subset\mathbb R^n$, write
$\cone S=\{\sum_{s\in S}a_ss:a_s\geq0\}$.
A polyhedral cone is \emph{pointed} if it contains no nonzero linear
subspace.  Its faces are its intersections with supporting hyperplanes,
together with the cone itself.
A \emph{fan} is a collection of pointed polyhedral cones closed under
faces, with every intersection a face of both cones.  Its \emph{support}
is the union of its cones, and it is \emph{complete} if this union is
$\mathbb R^n$.  A cone is \emph{simplicial} if its ray generators are
linearly independent.  A cone generated by integer vectors is
\emph{unimodular} if its primitive integral ray generators extend to a
lattice basis; primitive means that the coordinates have greatest common
divisor one.  These adjectives apply to a fan when they apply to each
cone.  A ray has
dimension one, and a facet has codimension one in its cone.

Recall that $g(v)$ is the exponent of the unique $w$-highest term of $v$
in the $C_0$-chart.
Let $G_C$ have columns $g(v)$ in the chosen ordering of $C$, and put
\[
  G_C=(g(v))_{v\in C},\qquad
  \sigma_C=\cone\{g(v):v\in C\}.
\]

\begin{lemma}\label{fan:unimodularity}
For every $C\in\mathscr C$, the matrix $G_C$ belongs to
$\GL_n(\mathbb Z)$.  For the exchange
\eqref{fan:exchange}, there is an exponent
$\alpha\in\supp E\subset\mathbb Z^{n-1}$ such that
\begin{equation}
  g(x)+g(x')=\sum_{j=1}^{n-1}\alpha_jg(s_j).
  \label{fan:wall-relation}
\end{equation}
It is the unique exponent maximizing
$\sum_j\alpha_j\langle w,g(s_j)\rangle$ on $\supp E$.
\end{lemma}

\begin{proof}
In the initial chart $G_{C_0}=I$.  Suppose that $G_C$ is unimodular.
The coordinates of $G_C^{\mathsf T}w$ are then linearly independent over
$\mathbb Q$.  Consequently, the Laurent polynomial $E$ has a unique
highest term for these coordinate weights.  Apply the maximum valuation
$\nu_{C_0,w}$ to \eqref{fan:exchange}.  The distinct terms of $E$
have distinct values, so its largest value cannot cancel, even if some
shared-coordinate exponents are negative.  The resulting scalar
equality, together with the rational independence of $w$, gives
\eqref{fan:wall-relation}.  Order $C$ and $C'$ so that shared variables
retain their positions and the exchanged variables occupy the same
position.  Then $G_{C'}$ is
obtained from $G_C$ by replacing the column $g(x)$ by
$-g(x)+\sum_j\alpha_jg(s_j)$.  This operation has determinant $-1$.
Induction along a mutation path proves the assertion.  In particular,
every $g(v)$ is a nonzero primitive integral vector.
\end{proof}

\begin{lemma}\label{fan:intersection}
For all $C,D\in\mathscr C$,
\begin{equation}
  \sigma_C\cap\sigma_D
   =\cone\{g(v):v\in C\cap D\}.
  \label{fan:exact-intersection}
\end{equation}
\end{lemma}

\begin{proof}
Let $q$ be a rational point of the intersection.  Since $G_C$ and $G_D$
are integral invertible matrices, $q$ has nonnegative rational
coordinates in both bases.  Clearing denominators gives
\[
  \sum_{v\in C}a_vg(v)=\sum_{v\in D}b_vg(v),
  \qquad a_v,b_v\in\mathbb Z_{\geq0}.
\]
The two cluster monomials $\prod_{v\in C}v^{a_v}$ and
$\prod_{v\in D}v^{b_v}$ have the same leading exponent, and hence are equal
by Lemma~\ref{lem:leading-injective}.  By Lemma~\ref{lem:primes}, their
factors are prime in $\mathcal U$, and two members of $\mathscr V$ are
associated in $\mathcal U$ only when they are equal.  Cancellation of prime
factors therefore gives $a_v=0$ for $v\in C\setminus D$ and $b_v=0$ for
$v\in D\setminus C$.  Thus $q$ belongs to the cone on the right of
\eqref{fan:exact-intersection}.  To pass to real points, the intersection
is defined by the rational inequalities $G_C^{-1}q\geq0$ and
$G_D^{-1}q\geq0$.  At a point of this intersection, the equalities among
these inequalities define a subspace with a rational basis, by Gaussian
elimination over $\mathbb Q$.  Approximate the point by rational linear
combinations of that basis.  Sufficiently close approximations preserve
the remaining, strict inequalities, and therefore stay in the
intersection.  Its rational points are thus dense.  The right-hand cone
of \eqref{fan:exact-intersection} is closed, so the proved inclusion
holds for every real point.  The other inclusion is immediate.
\end{proof}

\begin{theorem}\label{fan:complete}
The cones $\sigma_C$, for $C\in\mathscr C$, together with all their faces
form a finite complete simplicial unimodular fan $\Sigma_w$ in
$\mathbb R^n$.  Its rays are in bijection with $\mathscr V$, its maximal
cones are in bijection with $\mathscr C$, and
$G_C\in\GL_n(\mathbb Z)$ for every $C$.  Two maximal cones
share a facet if and only if their clusters are related by one mutation.
\end{theorem}

\begin{proof}
Unimodularity follows from Lemma~\ref{fan:unimodularity}.
The intersection in \eqref{fan:exact-intersection} is a face of each
simplicial cone, so the cones and their faces form a fan.  If two of its
rays coincide, their primitive integral generators coincide.
Lemma~\ref{lem:leading-injective}, applied to single variables, identifies
their labels.  The rays of a maximal cone therefore recover its cluster,
which proves both stated bijections.

Consider a facet of $\sigma_C$, obtained by omitting $g(x)$.
Mutation at $x$ supplies the cone $\sigma_{C'}$ in
\eqref{fan:exchange}.  The variables $x$ and $x'$ cannot be coefficient-unit
associates: otherwise the exchange equation would express $x^2$ as an
element of $K(s_1,\ldots,s_{n-1})$, contradicting the algebraic
independence of the coordinates of $C$.  Therefore
\eqref{fan:exact-intersection} identifies the common face with precisely
the given facet.  Relation~\eqref{fan:wall-relation} puts $g(x)$ and
$g(x')$ on opposite sides of its linear span.  A facet of a geometric fan
has at most one full-dimensional cone on either side: two such cones on
the same side would have intersecting interiors near a relative interior
point of the facet.  Every facet thus has exactly two incident maximal
cones.  This also proves the assertion about mutation adjacency.

It remains to prove completeness.  The support of $\Sigma_w$ is closed,
because the fan is finite.  If its complement were nonempty, choose a
segment from the interior of one maximal cone to this open complement.
For $n\geq2$, fix its initial point $a$ outside the finitely many facet
hyperplanes.  For a face $F$ of codimension at least two, endpoints whose
segment from $a$ meets $F$ lie in $a+\operatorname{span}(F-a)$, which has
dimension at most $n-1$.  Avoiding these finitely many sets gives a
segment meeting only interiors of maximal cones and relative interiors
of facets.  Its facet crossings are transverse.  At its first exit from
the support it therefore meets the relative interior of a facet.  The
second cone across that facet contains the continuation of the segment
for a positive distance, a contradiction.  When $n=1$, mutation already
supplies both rays of $\mathbb R$.  This proves completeness.
\end{proof}

\section{Representatives in a normalized pattern}
\label{sec:representatives}

The complete fan supplies connectivity among seeds containing the same
variable class.  This identifies their actual representatives in a finite
normalized pattern.

\begin{lemma}\label{norm:star}
Let $\Sigma$ be a finite complete simplicial fan in a real vector space
$V$, and let $\rho$ be one of its rays.  The images of the cones containing
$\rho$ under $\pi:V\longrightarrow V/\operatorname{span}(\rho)$ form a
complete fan.  The maximal cones of $\Sigma$ containing $\rho$ can be
joined by a sequence of maximal cones in which successive intersections
are facets containing $\rho$.
\end{lemma}

\begin{proof}
Choose $0\ne r\in\rho$.  A simplicial cone containing $\rho$ projects to
a pointed simplicial cone; its faces are the projections of the faces
containing $\rho$.  For cones $\sigma,\tau$ containing $\rho$, suppose
that $a\in\sigma$ and $b\in\tau$ have the same image.  Then $a-b$ is a
real multiple of $r$.  Adding a nonnegative multiple of $r$ to one of
$a,b$ gives a common lift in $\sigma\cap\tau$.  Hence
\[
  \pi(\sigma)\cap\pi(\tau)=\pi(\sigma\cap\tau).
\]
The face functionals for faces containing $\rho$ vanish on $r$ and
descend to the quotient.  These observations prove the fan property.
Moreover, maximal cones with the same projection coincide: their
intersection contains $\rho$ and projects to a full-dimensional quotient
cone, so it is a full-dimensional common face.

For completeness, let $\bar u$ be a quotient vector and choose a lift
$u\in V$.  Each point $r+\varepsilon u$, with $\varepsilon>0$, belongs
to a maximal cone of $\Sigma$.  Along a sequence $\varepsilon\downarrow0$,
finiteness supplies one fixed cone $\sigma$ containing a subsequence of
these points.  By closure $r\in\sigma$, so $\rho$ is a face of $\sigma$.
Projecting and rescaling shows that $\bar u\in\pi(\sigma)$.

Finally, the maximal cones of a finite complete fan are connected through
facets.  For dimension at least two, choose interior points in the two
cones outside the facet hyperplanes, and join them through an
intermediate point avoiding the finitely many sets of dimension at most
$\dim V-1$ described in the proof of
Theorem~\ref{fan:complete}.  The two segments cross only facets, giving
the required sequence.  In dimension one the two maximal cones meet at
the origin, and dimension zero is immediate.  Apply this observation to
the quotient fan.  Its maximal cones have unique lifts.  Their adjacent
intersections lift to common faces containing $\rho$ of dimension
$\dim V-1$, since projection lowers their dimension by one.  Thus the
lifted sequence has the required facet intersections.
\end{proof}

\begin{proposition}\label{norm:representatives}
In a finite normalized ordinary LP pattern, any two cluster variables
that differ by a unit of $R$ are the same element of the ambient field.
Consequently, its actual clusters and variables label the maximal cones
and rays of $\Sigma_w$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:seed-rigidity}, a cluster of variable classes determines
the seed equivalence class.  Normalization therefore makes the original
seeds correspond bijectively to the maximal cones of $\Sigma_w$.
Fix a variable class and its ray $\rho$.  By Lemma~\ref{norm:star}, any
two maximal cones containing $\rho$ can be joined by facet crossings that
all contain $\rho$.  By Theorem~\ref{fan:complete}, each crossing is the
mutation at the variable omitted from the shared facet.  Seed rigidity
and normalization identify the seed obtained by that actual mutation
with the original seed labeling the next cone.  Since the omitted
variable does not label $\rho$, mutation leaves the coordinate labeling
$\rho$ unchanged as a rational function.  This holds at every crossing,
so all occurrences of the chosen variable class agree exactly.
\end{proof}

\section{Newton widths and the polytope}
\label{sec:polytope}

For $v\in\mathscr V$, $T\in\mathscr C$, and $1\leq j\leq n$, define
\begin{align}
  \width_{T,j}(v)
    &=\max_{a\in P_T(v)}a_j-\min_{a\in P_T(v)}a_j\notag\\
    &=h_{T,v}(e_j)+h_{T,v}(-e_j),\label{poly:width}\\
  H(v)&=\sum_{T\in\mathscr C}\sum_{j=1}^n
              \width_{T,j}(v).
  \label{poly:H}
\end{align}
The sum is finite and $H(v)\in\mathbb Z_{\geq0}$.
For an ordering $C=(x_1,\ldots,x_n)$, let $x_i'$ be the exchanged
coordinate in the adjacent chart and put $E_{C,i}=x_i x_i'$.  Its exponent
vectors in the $C$-coordinates have zero $i$th entry.  Set
\begin{align}
  M&=\max\left(0,
      \max_{\substack{C\in\mathscr C,\ 1\leq i\leq n\\
                \beta\in\supp_C E_{C,i}}}
      \left(\sum_{j=1}^n\beta_j-2\right)\right),
       \label{poly:M}\\
  \omega(v)&=(M+1)H(v)+1.
       \label{poly:height}
\end{align}
Thus $\omega(v)$ is a positive integer.  The definitions of $H$ and $M$
depend only on Laurent supports and are independent of $w$.

For the wall relation \eqref{fan:wall-relation} and any function $a$ on
$\mathscr V$, write
\[
  \Delta_\alpha a=a(x)+a(x')-\sum_{j=1}^{n-1}\alpha_ja(s_j).
\]

\begin{lemma}\label{poly:slack}
For every exchange wall, $\Delta_\alpha\omega>0$.  More precisely,
\[
  \Delta_\alpha\omega\geq
  \begin{cases}
    1,&\text{if $E$ has at least two Laurent monomials},\\
    2,&\text{if $E$ has one Laurent monomial}.
  \end{cases}
\]
\end{lemma}

\begin{proof}
Fix a chart $T$ and a weight $u\in\mathbb R^n$, and put
$a(v)=h_{T,v}(u)$.  Support-function transport
(Proposition~\ref{prop:transport}) applied to \eqref{fan:exchange} gives
\begin{equation}
  a(x)+a(x')
    =\max_{\beta\in\supp E}
                \sum_j\beta_ja(s_j)
    \geq\sum_j\alpha_ja(s_j).
  \label{poly:weak-wall}
\end{equation}
In particular, each summand in \eqref{poly:width} has nonnegative wall
slack, and hence $\Delta_\alpha H\geq0$.

In the exchange chart $C=\{x,s_1,\ldots,s_{n-1}\}$, every old
coordinate has width zero.  Since $x'=E/x$, its widths are those of $E$, with zero
width in the $x$-coordinate.  The slack contributed by this chart is
therefore
\begin{equation}
  \sum_{j=1}^{n-1}
    \left(\max_{\beta\in\supp E}\beta_j
          -\min_{\beta\in\supp E}\beta_j\right).
  \label{poly:own-chart}
\end{equation}
If $E$ has at least two monomials, this is a positive integer.  All other
chart contributions are nonnegative by \eqref{poly:weak-wall}, so
$\Delta_\alpha H\geq1$.  Since
$\sum_j\alpha_j-2\leq M$, formula~\eqref{poly:height} yields
\[
  \Delta_\alpha\omega
     =(M+1)\Delta_\alpha H+2-\sum_j\alpha_j
     \geq (M+1)-M=1.
\]

Suppose instead that $E$ is a single Laurent monomial.  Its ordinary
exchange polynomial is then a monomial.  No mutable variable divides an
ordinary exchange polynomial, so this polynomial is a constant
irreducible nonunit of $R$.  The Laurent-hat correction has only
nonpositive exponents.  Consequently,
\[
  E=c\prod_js_j^{-d_j},\qquad
  c\in R\setminus\{0\},\quad d_j\in\mathbb Z_{\geq0},\quad
  \alpha_j=-d_j\leq0.
\]
Equality holds in \eqref{poly:weak-wall} for every $T,u$, because the
maximum has one term.  Thus $\Delta_\alpha H=0$ and
\[
  \Delta_\alpha\omega=2-\sum_j\alpha_j\geq2.
\]
\end{proof}

A polytope is the convex hull of finitely many points.  Its faces are the
sets on which a linear functional attains its maximum, together with the
empty face.  Vertices have dimension zero, and facets have codimension
one.  An $n$-dimensional polytope is \emph{simple} if exactly $n$ facets
meet at each vertex, and it is a \emph{lattice polytope} if its vertices
belong to the ambient lattice.  For a nonempty face $F$ of a
full-dimensional polytope $P\subset(\mathbb R^n)^*$, its outer normal
cone is
\[
 N_P(F)=\{z\in\mathbb R^n:
       \langle p,z\rangle=\max_{q\in P}\langle q,z\rangle
       \text{ for every }p\in F\}.
\]
These cones form the \emph{normal fan} of $P$; a fan realized in this way
is called \emph{regular}.  For $0\in\operatorname{int}P$, the polar is
\[
 P^\circ=\{z\in\mathbb R^n:\langle p,z\rangle\leq1
                         \text{ for every }p\in P\}.
\]

For each cluster $C$, let $p_C\in(\mathbb R^n)^*$ be the unique solution
of
\begin{equation}
  G_C^{\mathsf T}p_C=\omega_C,
  \qquad \omega_C=(\omega(v))_{v\in C}.
  \label{poly:vertices}
\end{equation}
The conventions identify dual vectors with column coordinate vectors in
this equation.  By unimodularity, $p_C\in(\mathbb Z^n)^*$.
On $\sigma_C$, define
\begin{equation}
  \psi(z)=\langle p_C,z\rangle.
  \label{poly:PL}
\end{equation}
The exact intersection formula makes this a well-defined continuous,
positively homogeneous piecewise-linear function on $\mathbb R^n$.

\begin{lemma}\label{poly:support}
The function $\psi$ is convex, and its full-dimensional maximal cones of
linearity are precisely the $\sigma_C$.  More precisely,
\begin{equation}
  \psi(z)\geq\langle p_C,z\rangle\quad\text{for all $z$},\qquad
  \{z:\psi(z)=\langle p_C,z\rangle\}=\sigma_C.
  \label{poly:equality-cone}
\end{equation}
\end{lemma}

\begin{proof}
Across the wall \eqref{fan:wall-relation}, the two linear pieces agree on
the shared facet, while
\begin{align*}
  \langle p_{C'},g(x')\rangle-\langle p_C,g(x')\rangle
    &=\omega(x')-\left(\sum_j\alpha_j\omega(s_j)-\omega(x)\right)\\
    &=\Delta_\alpha\omega>0.
\end{align*}
Thus the new linear piece is strictly larger on the side of the wall
containing $\sigma_{C'}$, and strictly smaller on the other side.
Along any line meeting only relative interiors of maximal cones and
facets, the slope of $\psi$ increases at each facet crossing.  Its
restriction to that line is convex.  The exceptional endpoints lie in
the finite union of sets of dimension at most $n-1$ used in
Theorem~\ref{fan:complete}.  Thus such segments approximate every
segment, and continuity proves convexity on all of $\mathbb R^n$.

Choose $z_0$ in the interior of $\sigma_C$.  The function is linear in a
neighborhood of $z_0$ with slope $p_C$.  Convexity on the segment from
$z_0$ to any $z$ gives
$\psi(z)\geq\psi(z_0)+\langle p_C,z-z_0\rangle
=\langle p_C,z\rangle$.
The equality set is a convex cone containing $\sigma_C$.  It cannot
contain a point $y\notin\sigma_C$.  Indeed, choose
$z_0\in\operatorname{int}\sigma_C$ so that the segment from $z_0$ to $y$
first exits $\sigma_C$ through the relative interior of a facet.  For a
face $F$ of codimension at least two, the choices whose segment meets
$F$ before reaching $y$ lie in
$y+\operatorname{span}(F-y)$, of dimension at most $n-1$.  Their finite
union has empty interior, so such a choice of $z_0$ exists.  Convexity
would force equality with $\langle p_C,\cdot\rangle$
along the whole segment, whereas the strict wall inequality forces a
strictly larger slope immediately after that exit.  This contradiction
proves \eqref{poly:equality-cone} and the statement about linearity cones.
\end{proof}

\Needspace{18\baselineskip}
\begin{theorem}\label{poly:theorem}
For a finite normalized ordinary LP pattern of rank $n$, the set
\begin{equation}
  P_w(\mathcal A)=
    \left\{p\in(\mathbb R^n)^*:
      \langle p,g(v)\rangle\leq\omega(v)
      \text{ for every }v\in\mathscr V\right\}
  \label{poly:inequalities}
\end{equation}
is a full-dimensional simple lattice polytope with normal fan $\Sigma_w$.
Its vertices are $p_C$, its facets are
\[
  F_v=\{p\in P_w(\mathcal A):\langle p,g(v)\rangle=\omega(v)\},
\]
and
\begin{equation}
  p_C\in F_v\quad\Longleftrightarrow\quad v\in C.
  \label{poly:incidence}
\end{equation}
For every set $S\subseteq\mathscr V$, the intersection
$\bigcap_{v\in S}F_v$ is nonempty if and only if $S$ is contained in a
cluster.  In that case it has codimension $|S|$ and vertices
\begin{equation}
  \{p_C:S\subseteq C\}.
  \label{poly:face-vertices}
\end{equation}
These intersections give all nonempty faces, with the empty set $S$
corresponding to the whole polytope.  In particular, the cluster complex
is the boundary complex of the polar polytope, and the edge graph of
$P_w(\mathcal A)$ is the exchange graph.
\end{theorem}

\begin{proof}
By Lemma~\ref{poly:support}, every $p_C$ satisfies all the inequalities
in \eqref{poly:inequalities}, and
\begin{equation}
  \psi(z)=\max_{C\in\mathscr C}\langle p_C,z\rangle.
  \label{poly:max}
\end{equation}
Conversely, if $p$ satisfies these inequalities, write an arbitrary
$z\in\mathbb R^n$ in a cone $\sigma_C$ as
$z=\sum_{v\in C}a_vg(v)$, with $a_v\geq0$.  Then
\[
  \langle p,z\rangle\leq\sum_{v\in C}a_v\omega(v)=\psi(z).
\]
If $p$ were outside $\conv\{p_C:C\in\mathscr C\}$,
a separating linear functional would contradict this inequality and
\eqref{poly:max}.  Therefore
\begin{equation}
  P_w(\mathcal A)=\conv\{p_C:C\in\mathscr C\}.
  \label{poly:hull}
\end{equation}
It is bounded, and $0$ satisfies all finitely many defining inequalities
strictly because $\omega(v)>0$.  Hence it is full-dimensional.

For the outer-normal convention, the normal cone at $p_C$ is the set of
$z$ for which $\langle p_C,z\rangle$ is the maximum in
\eqref{poly:max}.  By \eqref{poly:equality-cone}, this cone is exactly
$\sigma_C$.  In particular $p_C$ is a vertex.  Distinct clusters have
distinct cones and therefore distinct vertices, and \eqref{poly:hull}
lists all the vertices.  The maximal normal cones are precisely the
maximal cones of $\Sigma_w$, so the full normal fan is $\Sigma_w$.
Consequently its rays correspond to facets, and all the inequalities in
\eqref{poly:inequalities} define distinct facets.

The rays of $\Sigma_w$ contained in $\sigma_C$ are precisely those
labeled by $C$.  Thus \eqref{poly:equality-cone}, evaluated on a ray
generator, gives \eqref{poly:incidence}.  Exactly the $n$ independent facets labeled by
$C$ meet at $p_C$, proving simplicity.  Formula~\eqref{poly:vertices}
shows that every vertex is integral, so the polytope is a lattice
polytope.

If $S\subseteq C$,
then $p_C$ lies in every $F_v$ with $v\in S$.  The independent active
normals at $p_C$ show that their intersection has codimension $|S|$.
More explicitly, near this vertex the $n$ active inequalities give
independent local coordinates; setting the coordinates indexed by $S$
to zero and the others to small positive values leaves all other
inequalities strict.  Conversely, a nonempty intersection of facets is
a face and has a vertex $p_C$; by \eqref{poly:incidence} its labels are
contained in $C$.  A face is the convex hull of its vertices, so its
vertex set is exactly \eqref{poly:face-vertices}.  Every face of a
polytope is the intersection of the facets containing it.  Simplicity
shows that a codimension-$k$ face is contained in exactly $k$ facets,
giving the claimed bijection and the entire reverse face order.

The polar has the explicit description
\[
 P_w(\mathcal A)^\circ
   =\conv\{g(v)/\omega(v):v\in\mathscr V\}.
\]
The defining inequalities give the inclusion from right to left.  For
the converse, a separating functional for a point outside this hull has
a positive maximum on the hull: completeness supplies a ray on which
the nonzero functional is positive.  Dividing by that maximum gives a
point of $P_w(\mathcal A)$ pairing to more than one with the separated
point, so that point is outside the polar.  By polarity, the facet
exposed by $p_C$ has exactly the vertices $g(v)/\omega(v)$ with $v\in C$.
They are affinely independent because the vectors $g(v)$ are linearly
independent.  These simplex facets and their faces therefore give exactly
the cluster complex.  Finally, edges correspond to
shared facets of maximal normal cones, which correspond to mutations by
Theorem~\ref{fan:complete}.  Proposition~\ref{norm:representatives}
identifies all these labels with the actual variables and clusters of
the original normalized pattern.
\end{proof}

\begin{example}[Constant exchanges]\label{poly:constant-exchange}
Let $\pi$ be an irreducible element of $R$, and take the initial cluster
$(x_1,\ldots,x_n)$ with $F_i=\pi$ for $1\leq i\leq n$.
Put $y=\pi/(x_1\cdots x_n)$.
The defining orders in \eqref{eq:hat-definition} are $e_{ij}=1$ for
$i\ne j$, since substitution leaves the constant $\pi$ unchanged.
Thus
\[
 \widehat F_i=\frac{\pi}{\prod_{j\ne i}x_j},
 \qquad x_i'=y.
\]
Every ordinary exchange polynomial remains $\pi$ under mutation, with
unit factor one.  The relation $x_1\cdots x_ny=\pi$ shows that mutation
in any $n$-element subset of $\{x_1,\ldots,x_n,y\}$ replaces the chosen
coordinate by the omitted one.  These are exactly the clusters: each is
obtained from the initial cluster by at most one mutation, and the
collection is closed under mutation.  Each subset generates the ambient
field, by solving the product relation for its missing variable, and
therefore is a transcendence basis.  The initial Laurent exponents
$e_1,\ldots,e_n,-\sum_i e_i$ are distinct, so the variables have distinct
coefficient-unit classes.  Hence the seeds form a finite normalized
pattern.

Every variable is a Laurent monomial in every cluster, so $H=0$.
The shared-coordinate exponents of each exchange are all $-1$, giving
$M=0$ and $\omega=1$.  The leading vectors are
$g(x_i)=e_i$ and $g(y)=-\sum_i e_i$.  Consequently the polytope is
\[
 \{p\in(\mathbb R^n)^*:p_i\leq1\ (1\leq i\leq n),
                      \ -\textstyle\sum_i p_i\leq1\}.
\]
At the initial-cluster vertex all $p_i$ equal one.  At the vertex for the
cluster omitting $x_i$, the active equations give $p_j=1$ for $j\ne i$
and $-\sum_jp_j=1$, hence $p_i=-n$.  Its vertices are therefore
$\mathbf1$ and $\mathbf1-(n+1)e_i$ for $1\leq i\leq n$, where
$\mathbf1=(1,\ldots,1)$.  Their differences from $\mathbf1$ are
linearly independent, so the polytope is an $n$-simplex.  For $n=1$ it is $[-1,1]$.
\end{example}

\begin{corollary}\label{cor:linear-polytope}
Every linear ordinary LP algebra over a UFD admits a finite normalized
pattern, and the cluster complex of every such pattern has the
polyhedral realization of Theorem~\ref{poly:theorem}.
For a face $F$ of the realizing polytope and a cluster variable $v$,
one has $F\subseteq F_v$ if and only if every cluster labeling a vertex
of $F$ contains $v$.  Thus Conjecture~7.6 of \cite{LPGraph16} holds
with a simple lattice polytope.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:daisey} supplies a finite normalization.
Apply Theorem~\ref{poly:theorem}.  Its vertex--facet incidence formula
gives the stated criterion, since a face is the convex hull of its
vertices and $F_v$ is a face.
\end{proof}
\section{Cluster-monomial bases}
\label{sec:basis}

Throughout this section, the normalized LP pattern is finite.  Let
\(\mathcal B\) be the set of its cluster monomials, formed from the fixed
representatives of cluster variables.  Thus every element of \(\mathcal B\)
is a coefficient-one monomial \(\mathbf x_C^a\), with
\(a\in\mathbb Z_{\geq 0}^n\), in at least one cluster \(C\).
Repeated occurrences of the same element in different clusters give a
single element of \(\mathcal B\).

\Needspace{13\baselineskip}
\begin{proposition}[Coefficient extraction]
\label{prop:coeff-extraction}
Let \(b\in\mathcal B\), and choose a cluster \(C\) in which
\(b=\mathbf x_C^a\).  For every \(b'\in\mathcal B\), one has
\begin{equation}
\label{eq:monomial-coefficient-separation}
 [\mathbf x_C^a]b'=
 \begin{cases}
 1,&b'=b,\\
 0,&b'\ne b.
 \end{cases}
\end{equation}
In particular, \(\mathcal B\) is \(R\)-linearly independent.  If
\(f=\sum_{b'\in\mathcal B}c_{b'}b'\) is a finite \(R\)-linear
combination, then
\begin{equation}
\label{eq:basis-coefficient-extraction}
 c_b=[\mathbf x_C^a]f.
\end{equation}
The right-hand side is the Laurent coefficient in \(R\), for any cluster
containing \(b\) as a monomial.
\end{proposition}

\begin{proof}
Suppose that \([\mathbf x_C^a]b'\ne 0\).  Since
\(P_C(b)=\{a\}\), this implies
\[
 P_C(b)\subseteq P_C(b').
\]
Lemma~\ref{lem:avoidance} gives \(b=b'\).  The coefficient of
\(\mathbf x_C^a\) in \(b\) is one, which proves
\eqref{eq:monomial-coefficient-separation}.  Taking this coefficient
in a finite linear combination proves
\eqref{eq:basis-coefficient-extraction}.  Applied to a relation with
sum zero, the same identity makes every coefficient of the relation
zero.
\end{proof}

\begin{theorem}
\label{thm:basis}
For a finite normalized ordinary LP pattern over a UFD \(R\), the cluster
monomials form an \(R\)-basis of the upper algebra \(\mathcal U\), and
\[
 \mathcal U=\mathcal A.
\]
For every \(f\in\mathcal U\), its coefficient at a cluster monomial
\(b\) is given by \eqref{eq:basis-coefficient-extraction}.
\end{theorem}

\begin{proof}
Linear independence follows from
Proposition~\ref{prop:coeff-extraction}.  We prove spanning by a
finite reduction.

Use the fixed initial cluster \(C_0\) and weight \(w\).  For a nonzero
\(f\in\mathcal U\), let \(\gamma\in\mathbb Z^n\) be its leading
exponent in \(C_0\); thus
\[
 h_{C_0,f}(w)=\langle\gamma,w\rangle.
\]
By Theorem~\ref{fan:complete}, there is a cluster \(C\) such that
\(\gamma\in\sigma_C\).  Since
\(\sigma_C=G_C\mathbb R_{\geq 0}^n\) and
\(G_C\in\GL_n(\mathbb Z)\), the vector
\[
 a=G_C^{-1}\gamma
\]
belongs to \(\mathbb Z_{\geq 0}^n\).  Put
\(b=\mathbf x_C^a\).  Multiplicativity of leading terms gives
\(g(b)=G_Ca=\gamma\).  If \(\gamma\) lies in several cluster cones,
Lemma~\ref{lem:leading-injective} shows that the resulting cluster
monomial is the same.

For each \(v\in C\), the \(v\)-coordinate of the transported
weight \(\tau_{C_0,C}(w)\) is
\[
 h_{C_0,v}(w)=\langle g(v),w\rangle.
\]
Thus this weight is \(w_C=G_C^{\mathsf T}w\).  Its coordinates
are \(\mathbb Q\)-linearly independent because \(G_C\) is unimodular.  By
Proposition~\ref{prop:transport},
\begin{equation}
\label{eq:matching-leading-weight}
 h_{C,f}(w_C)
 =h_{C_0,f}(w)
 =\langle\gamma,w\rangle
 =\langle a,w_C\rangle.
\end{equation}
There is a unique leading exponent of \(f\) in the cluster \(C\).
Equation~\eqref{eq:matching-leading-weight} and the
\(\mathbb Q\)-linear independence of the coordinates of \(w_C\)
force that exponent to be \(a\).  Consequently
\[
 c=[\mathbf x_C^a]f\in R\setminus\{0\}
\]
is its leading coefficient, which lies in \(R\) since
\(f\in\mathcal U\subseteq R[\mathbf x_C^{\pm1}]\).
The coefficient of \(\mathbf x_C^a\) in \(b\) is one, so
subtracting \(cb\) cancels this term.

The occurrence of this term implies
\(P_C(b)=\{a\}\subseteq P_C(f)\).  Applying
Proposition~\ref{prop:transport} yields
\begin{equation}
\label{eq:reduction-newton-containment}
 P_D(b)\subseteq P_D(f)
 \qquad\text{for every cluster }D.
\end{equation}
Set \(f_1=f-cb\).  This remains in \(\mathcal U\).  If it is
nonzero, cancellation of the leading term in the cluster \(C\)
gives
\[
 h_{C,f_1}(w_C)<h_{C,f}(w_C),
 \qquad
 h_{C_0,f_1}(w)<h_{C_0,f}(w),
\]
where the second inequality is again transported by
Proposition~\ref{prop:transport}.  Moreover,
\eqref{eq:reduction-newton-containment} implies
\begin{equation}
\label{eq:remainder-newton-containment}
 P_D(f_1)\subseteq P_D(f)
 \qquad\text{for every cluster }D
\end{equation}
whenever \(f_1\ne0\).

Repeat the construction for each nonzero remainder.  By
\eqref{eq:remainder-newton-containment}, all its leading exponents
in \(C_0\) belong to the fixed finite set
\[
 P_{C_0}(f)\cap\mathbb Z^n.
\]
Their scalar products with \(w\) strictly decrease at every step.
The procedure therefore ends after at most
\(\#(P_{C_0}(f)\cap\mathbb Z^n)\) subtraction steps, and expresses
\(f\) as a finite \(R\)-linear combination of elements of
\(\mathcal B\).

Every cluster monomial belongs to \(\mathcal A\), so spanning gives
\(\mathcal U\subseteq\mathcal A\).  The Laurent phenomenon gives
the reverse inclusion.  Finally,
Proposition~\ref{prop:coeff-extraction} identifies each coefficient
of the resulting unique expansion.
\end{proof}

For graph LP algebras, the basis assertion is already the theorem of
Dantas e Moura, Telekicherla Kandalam, and Woodruff
\cite[Theorem~1.1]{DKW25}.  Theorem~\ref{thm:basis} obtains that
assertion from the finite leading fan and extends it to all finite
normalized ordinary LP patterns.  The coefficient formula
\eqref{eq:basis-coefficient-extraction} will also determine the
positive cone in the graph case.

\section{Atomicity for graph LP algebras}
\label{sec:graph-atomicity}

\subsection{Graph seeds and their canonical variables}

Let \(\Gamma\) be a finite directed graph on \([n]=\{1,\ldots,n\}\),
without loops or multiple edges.  Set
\[
 R=\mathbb Z[A_1,\ldots,A_n],
 \qquad R_+=\mathbb N[A_1,\ldots,A_n],
\]
where the \(A_i\) are algebraically independent and
\(\mathbb N=\mathbb Z_{\geq0}\).  The standard graph LP algebra
\(\mathcal A_\Gamma\) has initial cluster
\((X_1,\ldots,X_n)\) and exchange polynomials
\begin{equation}
\label{eq:graph-initial-seed}
 F_i=A_i+\sum_{i\longrightarrow j}X_j
 \qquad(i\in[n]).
\end{equation}
We use the canonical graph normalization, described next.

For \(I\subseteq[n]\), an acyclic function on \(I\) is a map
\(f:I\longrightarrow[n]\) such that, for each \(i\in I\), either
\(f(i)=i\) or \(i\longrightarrow f(i)\) is an edge of \(\Gamma\),
and the arrows \(i\longrightarrow f(i)\) have no directed cycle
of length greater than one.  The fixed points of \(f\) mark roots.
Define
\begin{equation}
\label{eq:forest-variable}
 Y_I=
 \frac{\displaystyle\sum_{f\text{ acyclic on }I}
                 \prod_{i\in I}\operatorname{wt}_i(f)}
      {\displaystyle\prod_{i\in I}X_i},
 \qquad
 \operatorname{wt}_i(f)=
 \begin{cases}
 A_i,&f(i)=i,\\
 X_{f(i)},&f(i)\ne i,
 \end{cases}
\end{equation}
and put \(Y_\varnothing=1\).  In particular,
\[
 Y_{\{i\}}=\frac{A_i+\sum_{i\longrightarrow j}X_j}{X_i}.
\]
The all-root function occurs in the numerator of
\eqref{eq:forest-variable}; hence each \(Y_I\) is nonzero.  These
formulas fix the canonical representatives of the graph variables.

We recall the cluster description that will be used.  A nonempty
subset of \([n]\) is called strongly connected when its induced
subgraph is strongly connected; singletons are included.  A
collection \(\mathcal N\) of nonempty strongly connected subsets
is nested if the following conditions hold:
\begin{enumerate}
\item Any two members of \(\mathcal N\) are either contained one
in the other or disjoint.
\item For every pairwise disjoint subcollection
\(I_1,\ldots,I_k\) of \(\mathcal N\), the sets \(I_1,\ldots,I_k\)
are precisely the strongly connected components of the induced
subgraph on \(I_1\cup\cdots\cup I_k\).
\end{enumerate}
Its support is
\(S=\supp\mathcal N=\bigcup_{I\in\mathcal N}I\).
It is maximal on its support if no further nonempty strongly
connected subset of \(S\) can be adjoined while preserving
nestedness.  The empty collection is maximal on its empty support.

The graph classification of Lam and Pylyavskyy
\cite[Theorem~1.1]{LPGraph16} states that the cluster variables are
exactly
\[
 X_i\quad(i\in[n]),
 \qquad
 Y_I\quad(I\ne\varnothing\text{ strongly connected}),
\]
and the clusters are exactly
\begin{equation}
\label{eq:graph-nested-cluster}
 C_{\mathcal N}
 =\{Y_I:I\in\mathcal N\}
  \cup\{X_i:i\notin\supp\mathcal N\},
\end{equation}
where \(\mathcal N\) ranges over nested collections maximal on
their support.  Such a collection satisfies
\(\lvert\mathcal N\rvert=\lvert\supp\mathcal N\rvert\),
so \eqref{eq:graph-nested-cluster} has \(n\) variables.  In
particular, the graph LP pattern is finite.  Thus
Theorem~\ref{thm:basis} applies to the canonical cluster monomials,
whose set we denote by \(\mathcal B_\Gamma\).

\subsection{The positive cone and multiplication}

We use Glew's Laurent-positivity theorem.

\begin{theorem}[Glew {\cite[Theorem~5.1]{Glew26}}]
\label{thm:glew}
For every cluster \(C_{\mathcal N}\) of the standard graph LP
algebra and every \(T\subseteq[n]\), one has
\[
 Y_T\in
 R_+\bigl[Y_I^{\pm1}\ (I\in\mathcal N),
           X_i^{\pm1}\ (i\notin\supp\mathcal N)\bigr].
\]
The same inclusion holds for every initial variable \(X_j\).
Consequently every graph cluster variable is a Laurent polynomial
with coefficients in \(\mathbb N[A_1,\ldots,A_n]\) in every cluster.
\end{theorem}

Let \(\mathscr C_\Gamma\) be the set of graph clusters.  Define the
universally positive cone by
\begin{equation}
\label{eq:graph-positive-cone}
 \mathcal A_{\Gamma,+}
 =\mathcal A_\Gamma\cap
   \bigcap_{C\in\mathscr C_\Gamma}
           R_+[\mathbf x_C^{\pm1}].
\end{equation}
An \(R\)-basis is atomic for this cone if its finite
\(R_+\)-linear combinations are exactly the elements of the cone.

\Needspace{18\baselineskip}
\begin{theorem}
\label{thm:graph-atomic}
The canonical cluster-monomial basis of a graph LP algebra is
atomic:
\begin{equation}
\label{eq:graph-atomic-decomposition}
 \mathcal A_{\Gamma,+}
   =\bigoplus_{b\in\mathcal B_\Gamma}R_+b.
\end{equation}
Here the direct sum means that every element has a unique finite
expansion with coefficients in \(R_+\).
For any \(b_1,b_2\in\mathcal B_\Gamma\), the structure constants in
\[
 b_1b_2=\sum_{b\in\mathcal B_\Gamma}m_{b_1,b_2}^{b}b
\]
belong to \(\mathbb N[A_1,\ldots,A_n]\).
More generally, every monomial in arbitrary cluster variables is
an \(\mathbb N[A_1,\ldots,A_n]\)-linear combination of cluster
monomials.  This proves
\cite[Conjecture~7.3(2)]{LPGraph16}.
\end{theorem}

\begin{proof}
By the graph classification and Theorem~\ref{thm:basis}, every
\(f\in\mathcal A_\Gamma\) has a unique finite expansion
\begin{equation}
\label{eq:graph-basis-expansion}
 f=\sum_{b\in\mathcal B_\Gamma}c_b b,
 \qquad c_b\in R.
\end{equation}
Suppose first that \(f\in\mathcal A_{\Gamma,+}\).  For each
\(b\in\mathcal B_\Gamma\), choose a cluster \(C\) containing it
as a monomial, say \(b=\mathbf x_C^a\).  By
Proposition~\ref{prop:coeff-extraction},
\[
 c_b=[\mathbf x_C^a]f.
\]
Since \(f\in R_+[\mathbf x_C^{\pm1}]\), this coefficient belongs
to \(R_+\).  This proves that the left-hand side of
\eqref{eq:graph-atomic-decomposition} is contained in the
right-hand side.

Conversely, Theorem~\ref{thm:glew} makes every cluster variable
universally positive.  In every cluster, Laurent polynomials with
coefficients in \(R_+\) are closed under addition and
multiplication.  Hence every cluster monomial, and every finite
\(R_+\)-linear combination of cluster monomials, lies in
\(\mathcal A_{\Gamma,+}\).  This proves the reverse inclusion in
\eqref{eq:graph-atomic-decomposition}.  Uniqueness follows from the
\(R\)-basis property.

Finally, a product of any finite collection of cluster variables
is an element of \(\mathcal A_\Gamma\) and is universally positive
by Theorem~\ref{thm:glew} and closure under multiplication.  Apply
\eqref{eq:graph-atomic-decomposition} to this product.  All its
cluster-monomial coefficients lie in \(R_+\), including the
structure constants of the products \(b_1b_2\).
\end{proof}

\Needspace{9\baselineskip}
For example, let \(\Gamma\) be the directed cycle
\(1\longrightarrow2\longrightarrow3\longrightarrow1\), and write
\(Y_i=Y_{\{i\}}\).  The product of the three singleton forest sums
enumerates all maps \(f:\{1,2,3\}\to\{1,2,3\}\) satisfying
\(f(i)=i\) or \(i\longrightarrow f(i)\).  Exactly one
of these functions has a nontrivial directed cycle, namely the
cycle itself, and its weight after division by \(X_1X_2X_3\) is
one.  Formula~\eqref{eq:forest-variable} therefore gives
\[
 Y_1Y_2Y_3=Y_{\{1,2,3\}}+1.
\]
Both terms on the right are cluster monomials.

\end{document}